\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exponential Dynamical Localization for the Kicked Rotor at Arbitrary Kick Strength},
  pdfauthor={Sayed Barez},
  pdfsubject={Spectral theory of the deterministic quantum kicked rotor}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}

\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ad}{\operatorname{adj}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\corr}{\mathcal{Q}}

\allowdisplaybreaks[2]
\title{Exponential Dynamical Localization for the\\Kicked Rotor at Arbitrary Kick Strength}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For each fixed real kick strength and each fixed linear drift, we prove exponential dynamical localization for the deterministic cosine kicked rotor outside a set of quadratic frequencies of Hausdorff dimension zero. The result holds for every real analytic scalar kick. From each momentum site an exponential moment stays bounded uniformly over all integer times. For every irrational frequency the absolutely continuous spectrum is empty at every drift. We first show that the mean square displacement averaged over the drift is subquadratic. The proof uses opposite boundary values of two half-line resolvents and a scalar Toeplitz factorization. A finite-time consequence of this estimate controls exponentially weighted cofactors. Separation of finite-volume spectra then gives localization at fixed drift.
\end{abstract}

\section{Introduction}\label{sec:intro}

Write $e(t)=\exp(2\pi i t)$ and $\T=\R/\Z$. In the momentum basis
$(e_j)_{j\in\Z}$ of $\ell^2(\Z)$ let $Xe_j=je_j$. Under the Fourier
identification $e_j(\theta)=\exp(ij\theta)$ on the angular circle with
normalized measure, the cosine kicked rotor has one-period evolution
\begin{equation}\label{eq:model}
 U_{\alpha,\beta}=D_{\alpha,\beta}\exp(-iK\cos\theta),\qquad
 D_{\alpha,\beta}e_j=e(\alpha j^2+\beta j)e_j .
\end{equation}
Here $K\in\R$ and $\alpha,\beta\in\T$. The same phases act at every
step. The ordinary quadratic rotor has $\beta=0$. More generally, let
$A$ be multiplication by a real-valued, real analytic $2\pi$-periodic
function $a$ and put $S=\exp(-iA)$, $D=D_{\alpha,\beta}$ and $U=DS$.
Inner products are linear in their second variable.

\begin{thm}[Exponential dynamical localization]\label{th:main}
Fix $a$ and $\beta$. There is a set $\mathcal E(a,\beta)\subset\T$ of
Hausdorff dimension zero such that for every $\alpha\notin\mathcal E(a,\beta)$
the operator $U$ has pure point spectrum and, for some $\gamma>0$,
\begin{equation}\label{eq:moment}
 \sup_{n\in\Z}\ \sum_{x\in\Z} e^{\gamma|x-y|}
       |\langle e_x,U^n e_y\rangle|^2<\infty
       \qquad\text{for every }y\in\Z .
\end{equation}
In particular this holds for \eqref{eq:model} at every fixed $K\in\R$.
\end{thm}

The order of the quantifiers matters. The exceptional set may depend on
$K$ and $\beta$, and the exponent $\gamma$ may also depend on the
frequency. Section~\ref{sec:paths} treats the physical parametrization
in which the kick strength varies inversely with Planck's constant.

\subsection{Spectral estimates}

Let $m$ denote normalized Haar measure on the unit circle. For a unitary
$U$ define the total variation of its matrix spectral measure by
\[
 \corr(x,y)=\sup_{\|f\|_\infty\le1}
            |\langle e_x,f(U)e_y\rangle| ,
\]
where the norm is the pointwise supremum over the circle and $f$ is Borel.
It suffices to take continuous tests, by regularity of finite measures.
Put $\rho(x,y)=\bigl||x|-|y|\bigr|$ and $R_{xy}=\max(|x|,|y|)$.
We prove the following stronger estimate in the setting of
Theorem~\ref{th:main}. For constants $C,c,p>0$ one has
\begin{equation}\label{eq:loc}
 \corr(x,y)\le C e^{-c\rho(x,y)}
 \quad\text{if}\quad
 \rho(x,y)\ge C\bigl(1+\log(2+R_{xy})\bigr)^p .
\end{equation}
The radial distance allows for reflection symmetry between $j$ and
$-j$. For a fixed input $y$ we have $\rho(x,y)\ge |x-y|-2|y|$,
so \eqref{eq:loc} gives exponential decay in ordinary distance outside
a finite set depending on $y$.

Call $\alpha$ Diophantine if there exist $c_0>0$ and a finite integer
$\nu\ge2$ such that $\|k\alpha\|_{\T}\ge c_0 k^{-\nu}$ for all $k\ge1$.
Here $\|\cdot\|_{\T}$ is distance to the nearest integer.

\begin{thm}[Variation of the drift]\label{th:drift}
Fix $a$ and a Diophantine $\alpha$. Outside a set of drifts $\beta$
of Hausdorff dimension zero, \eqref{eq:loc} holds with $|x-y|$ in
place of $\rho(x,y)$ on both sides. There are $C,c,\delta>0$,
depending only on $a$ and $\alpha$, such that
\begin{equation}\label{eq:average}
 \int_0^1\corr(x,y)\,d\beta\le C\exp(-c|x-y|^\delta)
               \qquad(x,y\in\Z).
\end{equation}
\end{thm}

\begin{thm}[Absence of absolutely continuous spectrum]\label{th:singular}
For every real analytic kick $a$, every irrational $\alpha$ and every
$\beta$, the absolutely continuous subspace of $U_{\alpha,\beta}$ is zero.
\end{thm}

Theorem~\ref{th:singular} allows singular continuous spectrum. At rational
frequencies even the moment bound can fail. For example, at
$\alpha=\beta=0$, differentiating the multiplier $\exp(-inK\cos\theta)$
and applying Parseval gives
\[
                    \|XU^n e_0\|^2=\tfrac12 n^2K^2 .
\]

\subsection{Background and method}

Fishman, Grempel and Prange \cite{fgp} related the kicked rotor to
localization in a lattice equation. For the physical setting and the
role of resonant frequencies see \cite{review,guarneri}. Bourgain
\cite{bourgain} developed Green function estimates for small kicks.
Shi and Wen \cite{shi} prove localization at all couplings for the
self-adjoint lattice operator with nearest-neighbor hopping and diagonal
$\tan\pi(\theta+n^2\alpha)$ for almost every parameter pair. We use
quadratic exponential sums to control finite spectra, working throughout
with the unitary kicks obtained by restricting the generator before
exponentiating. This permits the ordinary cosine kick at any fixed
strength.

The first step is a subquadratic bound on the mean square displacement
averaged over $\beta$, with $\alpha$ arbitrary. A nonzero limiting
velocity would produce an absolutely continuous spectral component
carrying a positive current. In Sections~\ref{sec:velocity}--\ref{sec:exclusion}
we compare the motion on this component to two free half-lines in
opposite time directions. Centering the drift at $1/2$ places the two
resolvents in a common disk of analyticity. A determinant argument rules
out the resulting spectral identity. Section~\ref{sec:every} uses the
current across a moving cut to prove Theorem~\ref{th:singular}.

For localization only one finite time at which the averaged velocity
is small is needed. In Section~\ref{sec:tilt} this gives an upper bound
on cofactors after exponential conjugation. The coefficient in that
bound is strictly less than $1/2$, the limiting ratio of the distance
from the center to the boundary of an interval to its length.
Sections~\ref{sec:green} and~\ref{sec:window} combine this strict
inequality with a lower bound on the determinant and separation of two
finite spectra. The estimates at this stage apply at fixed drift.

\section{Velocity and current across a cut}\label{sec:velocity}
Throughout Sections~\ref{sec:velocity}--\ref{sec:exclusion} fix an arbitrary
frequency $\alpha$ and write $U_\beta=U_{\alpha,\beta}$. With $Te_j=e_{j+1}$
we have the covariance identity
\begin{equation}\label{eq:cov}
 T^{-h}U_\beta T^h=e(\alpha h^2+\beta h)\,U_{\beta+2h\alpha}
                      \qquad(h\in\Z).
\end{equation}
Multiplication of $U_\beta$ by a scalar phase changes neither its conjugation
action nor the quantities in the three theorems.

Consider the essentially bounded measurable operator fields $B_\beta$
satisfying the covariance below, with the indicated trace.
\[
 T^{-h} B_\beta T^h=B_{\beta+2h\alpha},\qquad
 \tau(B)=\int_0^1\langle e_0,B_\beta e_0\rangle\,d\beta.
\]
These fields form a finite von Neumann algebra, realized as the weakly
closed algebra of decomposable operators satisfying the covariance
identity. For a positive field the vanishing of the trace forces every
diagonal entry to vanish almost everywhere by translation, proving
faithfulness. Expanding a product at the origin and translating each
summand proves cyclicity, with absolute convergence by Cauchy--Schwarz.
The map $\mathcal L B=U^*BU$ is a trace-preserving automorphism.
Indeed the phase in \eqref{eq:cov} cancels. On the origin diagonal
the inverse automorphism acts by conjugation by $S$, and $S$ itself is
a covariant field.

Put
\[
 V=U^*[X,U]=S^*[X,S],\qquad
 V_m=U^{-m}[X,U^m]=\sum_{j=0}^{m-1}\mathcal L^j V .
\]
In angle coordinates $X=-i\partial_\theta$, so $V$ is multiplication by
$-a'$. In particular $V$ is bounded and self-adjoint, $\tau(V)=0$,
and $U$ and $U^{-1}$ preserve the domain of $X$. The mean ergodic
theorem in the Hilbert space with norm
$\|B\|_{2,\tau}^2=\tau(B^*B)$ gives
\begin{equation}\label{eq:mean}
          V_m/m\longrightarrow B,\qquad
       U^m[X,U^{-m}]/m\longrightarrow -B.
\end{equation}
The limit $B$ is a bounded self-adjoint field by the uniform operator
bounds and weak compactness. It is invariant under $\mathcal L$, hence
$B_\beta$ commutes with $U_\beta$ almost everywhere, and $\tau(B)=0$.

\begin{prop}[Vanishing averaged velocity]\label{prop:zero}
For every $\alpha\in\T$ the limits in \eqref{eq:mean} vanish. In particular
\begin{equation}\label{eq:zero}
  B=0,\qquad
  \lim_{m\to\infty}\frac1{m^2}\int_0^1\|XU^m e_0\|^2\,d\beta=0 .
\end{equation}
\end{prop}
Indeed the integral divided by $m^2$ equals $\|V_m/m\|_{2,\tau}^2$.
We prove $B=0$ by contradiction, completing the argument in
Section~\ref{sec:exclusion}.

\subsection{Directional escape in Abel mean}
Suppose $B\ne0$, and set $P=\one_{(0,\infty)}(B)$. Then $\tau(PB)>0$ by faithfulness and
zero trace. Let $\Pi$ be the projection on $j\ge1$, and write $L=\{j\le0\}$, $R=\{j\ge1\}$
for the two half-lines. We claim that for almost every drift, along a single sequence
$r_k\uparrow1$ and for every vector $h$,
\begin{align}
 (1-r)\sum_{n\ge1}r^{n-1}\|(1-\Pi)U^n P h\|^2&\longrightarrow0,\nonumber\\
 (1-r)\sum_{n\ge1}r^{n-1}\|\Pi U^{-n}P h\|^2&\longrightarrow0 .     \label{eq:escape}
\end{align}

First take $h=e_j$. From any sequence of integers $n$ tending to infinity one may extract a
subsequence giving almost-sure strong convergence of the two fields in \eqref{eq:mean}.
Indeed convergence in the tracial Hilbert norm $\|\cdot\|_{2,\tau}$ implies convergence in
mean square on every basis vector by covariance. Take a subsequence with summable squared
errors at the origin, use countability, and apply the uniform operator bounds. On this
subsequence
\[
          U^{-n} X U^n/n\longrightarrow B,\qquad
          U^n X U^{-n}/n\longrightarrow -B
\]
in strong resolvent sense, since the added summand $X/n$ tends to zero on the common
finite-support core. More explicitly, apply the bounded resolvents to the images of that
core under $B-i$ and $-B-i$, respectively, and then use density. For $P e_j$ the limiting
spectral measures have no mass at zero and lie on the positive and negative sides,
respectively. This proves convergence of the two escape errors on the subsequence. The
integrals of the errors over the drift therefore tend to zero along the full sequence, by
boundedness and the subsequence criterion. Abel averaging preserves that conclusion.
Another countable extraction gives \eqref{eq:escape} almost surely on the basis along
$r_k$. The square roots of the two averaged errors are seminorms bounded by the input norm,
so the assertion extends to all $h$.

\subsection{The current of the positive velocity subspace}
Let $J=U^*\Pi U-\Pi=S^*[\Pi,S]$. It is trace class because the Laurent coefficients $s_j$
decay exponentially and $\|[\Pi,T^j]\|_1=|j|$. For the invariant projection $P$,
\begin{equation}\label{eq:flux}
 \int_0^1\tr(P_\beta J)\,d\beta=\tau(PV)=\tau(PB)>0.
\end{equation}
In fact, for each $j$ the $|j|$ crossing entries of $[\Pi,T^j]$ have the same sign. The
corresponding entries of $P S^*$ have equal means by covariance. This gives exactly the
term with $jT^j$ in $[X,S]$. The other equality follows by invariance in the Hilbert-space
mean.

\begin{lem}\label{lem:singtrace}
If $P_s$ is the projection onto a singular reducing subspace of $U$,
then $\tr(P_s J)=0$.
\end{lem}
\begin{proof}
On that subspace the compression of $J$ has the form
$W^*CW-C$, where $W$ is the restricted unitary and $C$ is the compression
of $\Pi$. At stage $m$ take the first $m$ vectors in a countable dense
list. Choose a compact set of Lebesgue measure zero carrying all but
$1/m$ of the squared norm of each vector. Cover the set by finitely many
arcs whose total length in radians is less than $m^{-2}$, and partition
it into disjoint Borel pieces subordinate to the arcs. On each piece
project onto the span of the spectral restrictions of those $m$ vectors.
The sum $F_m$ of these orthogonal projections tends strongly to the
identity. On a piece contained in an arc of length $\ell$, subtracting
a scalar phase gives a commutator of trace norm at most $2m\ell$.
Consequently $\|[W,F_m]\|_1\le 2/m$. Since $W^*CW-C$ is trace class,
\[
 \tr(W^*CW-C)=\lim_m\tr\bigl(C(WF_mW^*-F_m)\bigr)=0.
\]
\end{proof}

By \eqref{eq:flux} there is a positive-measure set of drifts with
$\tr(P_\beta J)>0$. At each such drift Lemma~\ref{lem:singtrace}
implies that $U$ on the range of $P$ has a nonzero absolutely continuous
part. Denote the projection onto this part by $P_0\le P$. It reduces
$U$, and \eqref{eq:escape} holds with $P_0$ in place of $P$ wherever
it holds for all vectors, by applying it to $P_0h$. We will choose the
spectral representation at one drift at a time.

\section{A spectral equation on two half-lines}\label{sec:row}

Multiply $U$ by $e(-\beta/2)$ and use $D$ in this section and the next
two for the centered diagonal
\[
      D_{jj}= e(\alpha j^2+(j-\tfrac12)\beta).
\]
We use $\beta$ modulo two so that $w=e(-\beta/2)$ traverses the full circle. The dynamics
at drifts differing by one differ by a scalar, and all previous assertions about escape and
positive currents are unchanged.

Cut the \emph{generator} $A$ at the bond between 0 and 1. Write $A_0=A_{LL}\oplus A_{RR}$,
$S_0=e^{-i A_0}=S_L\oplus S_R$, $U_0=D S_0$. These cut half-line kicks are unitary. For some $c>0$ we have
\[
         S-S_0=W C W,\qquad W_{jj}=e^{-c|j|},\qquad \|C\|<\infty .
\]
Indeed the maximum of the row and column sums with weight $e^{b|i-j|}$ is a
submultiplicative matrix norm. It is finite at some $b>0$ for $A$, its cut and the
corresponding exponentials for times of modulus at most one. The entries of $A-A_0$ connect
opposite half-lines, with $|i-j|=|i|+|j|$. Duhamel's formula gives the same two-sided
localization of the kick difference, with a smaller exponent if needed. Removing two
weights $W$ with $c$ sufficiently small leaves an absolutely summable matrix.

Fix an admissible drift with $P_0\ne0$. Represent $U|_{P_0}$ by multiplication by $\zeta$
on a direct integral with normalized Lebesgue measure on the circle. Since $P_0 D W$ is
Hilbert--Schmidt, it is represented by a field of operators $F$ from $\ell^2(\Z)$ to the
spectral fibers satisfying
\[
    (P_0 D W h)(\zeta)=F(\zeta)h,\qquad
    \int\|F(\zeta)\|_{\rm HS}^2\,dm(\zeta)=\|P_0DW\|_{\rm HS}^2>0 .
\]
Expand on the countable coordinate basis to obtain this representation. Strict positivity
follows from dense range of $DW$.

Let $\Pi_L=1-\Pi$ and $\Pi_R=\Pi$. For input $DWh$ consider the sum
of Abel averages
\[
 \mathcal A_r h=(1-r)\sum_{n\ge1}r^{n-1}
 P_0\bigl(U^{-n}U_0^n\Pi_L+U^nU_0^{-n}\Pi_R\bigr)DWh .
\]
It tends weakly to zero along the radii in \eqref{eq:escape}. In the
first summand, testing against $g$ uses only the left component of
$U^nP_0 g$ because $U_0$ preserves each half-line. In the second,
it uses the right component of $U^{-n}P_0 g$. Apply Cauchy--Schwarz
with the Abel weights in each case. To evaluate the same averages in
the spectral representation, telescope the two products.
\begin{align*}
 U^{-n}U_0^n&=1-\sum_{j=0}^{n-1} U^{-j-1}(U-U_0)U_0^j,\\
 U^nU_0^{-n}&=1+\sum_{j=0}^{n-1} U^j(U-U_0)U_0^{-j-1}.
\end{align*}
The weights $(1-r)r^{n-1}$ give $r^j$ on each summand after averaging.
Substituting $U-U_0=DWCW$ and summing the geometric series gives
\begin{equation}\label{eq:row}
 \begin{aligned}
 (\mathcal A_r h)(\zeta)&=F(\zeta)(1-CM_r(\zeta))h,\\
 M_r(\zeta)&=W\big[(\zeta-rU_{0,L})^{-1}\oplus
                    (r\zeta-U_{0,R})^{-1}\big]DW .
 \end{aligned}
                    (r\zeta-U_{0,R})^{-1}\big]D W .
\end{equation}
For example, the series with the plus sign sums to
$(U_{0,R}-r\zeta)^{-1}$ before placing it inside the common minus sign. These series
converge in norm for $r<1$. The rows in \eqref{eq:row} converge weakly to zero in the
direct integral along the radii from \eqref{eq:escape} and have $L^2$ norm at most
$2\|h\|$. This bound uses the original averages of unitaries, even though the individual
resolvents need not be uniformly bounded.

\section{Agreement of the two boundary limits}\label{sec:analytic}

The two signs in \eqref{eq:row} are essential. For $|w|<1$ define on the respective half-lines
\[
 L(w)_{jj}=e(\alpha j^2)w^{1-2j}\ (j\le0),\qquad
 R(w)_{jj}=e(-\alpha j^2)w^{2j-1}\ (j\ge1).
\]
Both are analytic with norm at most $|w|$. Their strong radial boundary values are $D_L$
and $D_R^{-1}$, respectively. For $w,t$ in the open bidisk put
\begin{align}
 A_L(w,t)&=(1-tL(w)S_L)^{-1}tL(w),\nonumber\\
 A_R(w,t)&=-S_R^{-1}(1-t R(w)S_R^{-1})^{-1}.                     \label{eq:bidisk}
\end{align}
Each block is defined when just one variable has modulus one. For $|w|=1$, \eqref{eq:row} becomes
\[
      M_r=W\big[r^{-1}A_L(w,r\bar\zeta)\oplus A_R(w,r\zeta)\big]W .
\]
The Abel sum starts at $n=1$, so its left resolvent is $\bar\zeta(1-r\bar\zeta
U_{0,L})^{-1}$. This accounts for the scalar $1/r$, which tends to one. For $|w|<1,\
|\zeta|=1$ set
\[
      \mathcal M(w,\zeta)=W\big[A_L(w,\bar\zeta)\oplus A_R(w,\zeta)\big]W .
\]
For fixed $\zeta$, this is an analytic function of $w$ with values in
the trace class. The two procedures approach the boundary in different
variables. The following lemma identifies their limits.

\begin{lem}[Common boundary value]\label{lem:limit}
As $r\uparrow1$, both $M_r(w,\zeta)$ and $\mathcal M(r w,\zeta)$ converge in measure on the
two boundary circles to one and the same trace-class field $M(w,\zeta)$, in trace norm.
\end{lem}
\begin{proof}
Consider $H(w,t)=(1-tB(w))^{-1}$ for $B=L S_L$ or $R S_R^{-1}$. For a unit vector $v$,
$h=\langle v,H v\rangle$ has positive real part. Indeed $H+H^*=1+H^*(1-|t|^2 B^*B)H$. Both
axes $w=0$ and $t=0$ give $h=1$. For $0<p<1$, the analytic power $h^p$ has real part at
least $\cos(p\pi/2)|h|^p$. The mean value formula in either variable bounds its $p$-moment
on every inner circle by $1/\cos(p\pi/2)$, even if the other variable is already on the
unit circle. By continuity in norm in $t$ for interior $w$ and strong radial continuity in
$w$ for interior $t$, the same product-measure bound holds when either radius is one and
the other is smaller. The latter strong continuity follows by the Neumann series at fixed
interior $t$.

To check the order of limits, take the bounded scalar Cayley transform
$k=(h-1)/(h+1)$. Its bidisk Taylor coefficients are square summable by Parseval. It follows
that $k(rw,t)$ and $k(w,rt)$ on $\T^2$ tend to the same $L^2$ function. Indeed their
coefficients have respectively the factors $r^i$ and $r^j$ for the two nonnegative indices,
by first passing to the boundary in the other variable as justified above. This common
limit differs from $1$ almost everywhere. Otherwise $|h|$ would tend to infinity on a set
of positive measure along an almost everywhere convergent subsequence, contradicting the
uniform $p$-moment. Inverting the scalar transform proves agreement in measure for $h$.
Polarization proves it for all fixed entries with a uniform $p$-moment bound for unit test
vectors. This applies to \eqref{eq:bidisk} using $A_L=(H-1)S_L^{-1}$ and $A_R=-S_R^{-1}H$.
In particular the left block requires no varying test vector.

The substitutions $t=\bar\zeta$ and $t=\zeta$ preserve Haar measure. After multiplication
by the two $W$ factors the $p$-moments of the entries are bounded by $C_p
e^{-pc(|i|+|j|)}$. The same holds for the limit by Fatou along subsequences. Since the
$p$-th power of the trace norm is at most the sum of the $p$-th powers of absolute entries,
tails outside a finite square vanish uniformly in measure. Truncation proves the lemma.
\end{proof}

\section{Invertibility of the boundary operator}\label{sec:exclusion}

\subsection{The Fredholm determinant}
We prove that $1-C M(w,\zeta)$ is invertible almost everywhere.
For fixed $\zeta$ on the unit circle let
\[
                f_\zeta(w)=\det(1-C\mathcal M(w,\zeta)).
\]
We recall the elementary determinant facts being used. For a summable decomposition into
rank-one operators the determinant expands over finite subsets. The term corresponding to a
subset is bounded by the product of its rank-one norms, by Cauchy--Schwarz for exterior
products. This proves absolute convergence and, by expansion of a difference with at least
one error term, continuity in trace norm. Approximation by finite sums gives
multiplicativity and analyticity here, the latter by locally uniform convergence on compact
subdisks. An invertible identity plus trace-class perturbation has inverse of the same
form, so its determinant is nonzero. In the noninvertible case the Fredholm alternative
supplies a kernel vector. Finite compressions containing that vector have zero determinant
and converge on the perturbation in trace norm.

\subsection{The determinant at the center}
At $w=0$ the blocks in \eqref{eq:bidisk} are zero and $-S_R^{-1}$.
Writing $P_R$ for restriction to the right half-line, we claim
\[
  f_\zeta(0)=\det(1+C W P_R^* S_R^{-1} P_R W)\ne0 .
\]
Indeed invertibility of $1+AB$ is equivalent to that of $1+BA$, here reducing to
\[
           1+P_R W C W P_R^* S_R^{-1}
                     =(P_R S P_R^*) S_R^{-1}.
\]
The compression $P_R S P_R^*$ is invertible. Split $-ia$ into its strictly negative and
nonnegative Fourier parts. Their exponentials $s_-,s_+$, and both reciprocals, have
absolutely summable Fourier series with the respective one-sided supports. The compression
factors as the product of their two compressions in this order, since the rightmost
multiplier preserves $R$. Each compressed factor is inverted by compressing its reciprocal,
by the same one-sided property or its adjoint. This is where the scalar logarithm of the
kick enters. A unilateral shift compression of a symbol with nonzero winding need not be
invertible.

\subsection{The logarithmic integral}
For fixed $0<p<1$ the rank-one bound applied to matrix units gives
\[
  \log^+ |f_\zeta(w)|
  \le \sum_{i,j}\log(1+\|C\|\,|\mathcal M_{ij}(w,\zeta)|)
  \le C_{p,C}\sum_{i,j}|\mathcal M_{ij}(w,\zeta)|^p .
\]
The integrals at $w=r e^{it}$ are uniformly bounded even after averaging over $\zeta$, by
the proof of Lemma~\ref{lem:limit}. The submean inequality for the logarithm of the modulus
gives a uniform bound for the integrated $\log^-$ as well, since the nonzero central value
is independent of $\zeta$. Pass to a subsequence of the radii from \eqref{eq:escape} along
which both orders in Lemma~\ref{lem:limit} converge almost everywhere in trace norm.
Fatou's lemma for $\log^-$ yields
\begin{equation}\label{eq:inv}
                     \det(1-CM(w,\zeta))\ne0
                   \quad\text{for almost every }(w,\zeta).
\end{equation}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:zero}]
By Fubini choose a drift from the positive-measure set following
\eqref{eq:flux} for which \eqref{eq:escape} holds and the trace-norm
limits and \eqref{eq:inv} hold for almost all $\zeta$. At this drift
\eqref{eq:row} converges pointwise almost everywhere to
$F(\zeta)(1-CM(w,\zeta))h$. Its uniform $L^2$ bound makes the pointwise
limit the weak limit. Indeed, test first with bounded sections using
uniform integrability in $L^1$, then use density for arbitrary
square-integrable sections. The weak limit of $\mathcal A_r h$ is
zero. Taking $h$ from a countable dense set gives
\[
                     F(\zeta)(1-CM(w,\zeta))=0
                                  \quad\text{almost everywhere}.
\]
Equation \eqref{eq:inv} forces $F=0$ almost everywhere, contradicting
$\|P_0DW\|_{\rm HS}>0$. Hence $B=0$, which proves \eqref{eq:zero}.
\end{proof}

\section{Singular spectrum at every drift}\label{sec:every}

\begin{proof}[Proof of Theorem~\ref{th:singular}]
Return to the original uncentered phase. First fix any $\alpha$. We
show that the spectrum is singular for almost every drift. By
Proposition~\ref{prop:zero} and covariance, for every basis vector
$e_j$ we have
\[
  n^{-2}\int_0^1\|XU_\beta^n e_j\|^2\,d\beta\longrightarrow0 .
\]
Thus for each $b>0$ the drift average of the mass outside $|x|\le bn$
tends to zero. Take Ces\`aro averages over $0\le n<N$ with the
larger radius $bN$. Extract a subsequence in $N$ along which this
time-averaged escaping mass tends to zero for almost every drift,
simultaneously for all basis vectors and all rational $b>0$. By
density and the norm bound this holds for every input at each such drift.

If there were an absolutely continuous component, choose a nonzero vector $g$ in it with
bounded density, by spectral restriction. For every coordinate $y$,
\[
   \sum_{n\in\Z}|\langle e_y,U^n g\rangle|^2
                        \le \|d\mu_g/dm\|_\infty .
\]
This is Parseval applied in the spectral representation, with pointwise Cauchy--Schwarz.
Thus the time-averaged mass inside $bN$ is at most $(2b+1/N)\|d\mu_g/dm\|_\infty$,
contradicting convergence to $\|g\|^2$ along the subsequence for small $b$.

Now suppose $\alpha$ is irrational and some exceptional drift has such a vector $g$. The operator
\[
                        Y=\sum_{n\ge0}|U^n g\rangle\langle U^n g|
\]
is bounded positive by the same Parseval argument on arbitrary test vectors. It satisfies
$Y-UYU^*=|g\rangle\langle g|$. For a cut $\Pi_h=T^h\Pi T^{-h}$, $J_h=T^hJT^{-h}$,
telescoping the partial sums gives
\[
 \tr(YJ_h)=\lim_{n\to\infty}\|\Pi_h U^n g\|^2-\|\Pi_h g\|^2 .
\]
The limit of the first term exists by trace-class testing. It is
independent of $h$, since a change of cut is finite rank and $U^n g$
tends weakly to zero by the Riemann--Lebesgue lemma. As $h$ tends to
$+\infty$ and $-\infty$, the second term tends to $0$ and $\|g\|^2$,
respectively. In at least one direction $\tr(YJ_h)$ therefore has a
nonzero limit.

Along that direction choose translates whose drifts converge to one
of purely singular spectrum, using irrationality of $\alpha$. Extract
a weak operator limit $Y_\infty$ of $T^{-h}YT^h$. It commutes with
the limiting unitary, since the translates of the rank-one defect tend
weakly to zero and the translated unitaries, up to scalar, converge
strongly together with their adjoints by \eqref{eq:cov}. Also
$\tr(Y_\infty J)\ne0$ by trace-class testing. But the spectral
projections of $Y_\infty$ reduce this singular unitary. Approximating
$Y_\infty$ in norm by finite linear combinations of these projections
and applying Lemma~\ref{lem:singtrace} gives $\tr(Y_\infty J)=0$.
\end{proof}

\section{Cofactors under exponential conjugation}\label{sec:tilt}

From now on fix a Diophantine frequency $\alpha$. By
Proposition~\ref{prop:zero} choose a positive integer $m$ such that
\[
                  b_m=\tau(V_m^2)/m^2<1 .
\]
The criterion uses only a drift average at this one time. We will
deduce an estimate uniform in the drift.

\subsection{Limits of singular-value distributions}

For an integer interval $I$ of length $N$ let $A_I$ be the compression
of $A$ to $I$. With the original phase define $U_I=D_I e^{-i A_I}$ and
\[
       B_{s,I}=e^{sX}U_I e^{-sX}
\]
for small real $s$. On the full line define $B_s=D\exp(-iA_s)$,
where $(A_s)_{jk}=e^{s(j-k)}A_{jk}$. Exponential summability of the
Fourier coefficients gives norm analyticity near zero, with uniform
bounds for all finite intervals. This definition implements the
exponential conjugation without using an unbounded similarity on
the full Hilbert space.

For every continuous function $h$ on a common compact range of
the singular values we have
\begin{equation}\label{eq:haar}
 N^{-1}\tr h(|1-zB_{s,I}|)
     \longrightarrow \int_{|u|=1}\int_0^1
     \langle e_0,h(|1-u B_s|)e_0\rangle\,d\beta\,dm(u)
\end{equation}
uniformly in the position of $I$, the drift on the left and $|z|=1$.
The extra integration in the scalar phase $u$ accounts for the phase
in \eqref{eq:cov}. For powers one similarly has
\[
 N^{-1}\tr h(|B_{s,I}^m|)
            \longrightarrow \tau\big(h(|B_s^m|)\big),
\]
since the scalar cancels after taking the absolute value.

To prove these limits, approximate $t\mapsto h(\sqrt t)$ on the
squared singular-value range by polynomials. Truncate the exponentially
summable generator to fixed range, then truncate the series for the
exponential. All errors can be made arbitrarily small in norm,
uniformly in the interval. Except for a bounded number of sites at
the ends, the diagonal of each approximating polynomial at $j$ is a
continuous function of the pair
\[
                 (\alpha j^2+\beta j+\theta,\ 2\alpha j+\beta)
                                      \pmod1,\qquad e(\theta)=z.
\]
These pairs equidistribute uniformly over starting point, $\theta$ and $\beta$. For each
nonconstant character one uses a geometric sum for the linear case or fixed-step
differencing followed by geometric sums for the quadratic case. The latter has fixed
irrational leading coefficient. Trigonometric approximation proves \eqref{eq:haar}.

\subsection{Products over roots of unity}

Write $\log_+ t=\max(0,\log t)$ for $t>0$, with $\log_+0=0$.
We use $\ad$ for the classical adjugate.

\begin{lem}[Cofactor bound]\label{lem:adj}
For every fixed positive integer $m$ and sufficiently small $s$,
\[
 \limsup_{N\to\infty}\ \sup_{|I|=N,\,\beta,\,|z|=1}
    N^{-1}\log\|\ad(1-z B_{s,I})\|
        \le m^{-1}\tau(\log_+|B_s^m|).
\]

\end{lem}
\begin{proof}
Fix $l=km$ and $0<\epsilon<1$. Replace singular values below $\epsilon$ in each matrix
$1-\omega z B_{s,I}$, $\omega^l=1$, by $\epsilon$ without changing the singular vectors.
The product in any fixed order differs from $1-z^l B_{s,I}^l$ by at most $C_{l,s}\epsilon$
in operator norm by telescoping. Its $j$-th singular value in decreasing order is at most
$1+C_{l,s}\epsilon+\sigma_j(B_{s,I}^l)$. Since
$1+C_{l,s}\epsilon+t\le(2+C_{l,s}\epsilon)\max(1,t)$
for $t\ge0$, taking logarithms of determinant moduli yields
\begin{align*}
 \sum_{\omega^l=1}\tr\log\max(\epsilon,|1-\omega zB_{s,I}|)
    &\le N\log(2+C_{l,s}\epsilon)
                   +k\tr\log_+|B_{s,I}^m|.
\end{align*}
Here we used submultiplicativity of the maximum of all exterior-power
norms, including degree zero. Its logarithm is the sum of the positive
logarithms of the singular values. Applying this to the $k$-th power
of $B_{s,I}^m$ gives the last term.

The adjugate norm is the product of all but the smallest singular
value. Thus its logarithm is bounded by the individual truncated
trace at $\omega=1$ plus $\log(1/\epsilon)$. By \eqref{eq:haar} all
$l$ normalized traces on the left have the same limit, uniformly over
the parameters in the supremum. Divide by $lN$ and send $N$ to infinity
at fixed $l,\epsilon$. This bounds the normalized logarithm of the
adjugate in the limit superior by
\[
 \frac{\log(2+C_{l,s}\epsilon)}{l}
                  +\frac{1}{m}\tau(\log_+|B_s^m|).
\]
First let $\epsilon$ decrease to zero and then let $k$ tend to infinity.
\end{proof}

\subsection{The strict inequality}

For fixed $m$, differentiation gives
$|B_s^m|=1+sV_m+O_m(s^2)$ in norm, uniformly over the drift.
Indeed the derivative of the tilted power at zero is $[X,U^m]$, so the
derivative of its squared absolute value is $2V_m$. Taking the logarithm
near the identity, dividing by $|s|$ and using continuity of the positive
part in the continuous functional calculus gives, for either sign of $s$,
\[
 m^{-1}\tau(\log_+|B_s^m|)
       =\frac{|s|}{2m}\tau|V_m|+o_m(|s|)
       \le\frac{|s|}2\sqrt{b_m}+o_m(|s|).
\]
Here $\tau V_m=0$, so the traces of the positive and negative parts
are equal. Since $b_m<1$, choose $a_0$ strictly between
$\sqrt{b_m}/2$ and $1/2$. Fix $s>0$ small enough that the preceding
bound is strictly below $sa_0$ for both signs, and that $4s$ is less
than an exponent of summability of the Fourier coefficients of $a$.
Lemma~\ref{lem:adj} gives, for all sufficiently large $N$,
\begin{equation}\label{eq:strict}
 \max_{\pm}\ \sup_{|I|=N,\,\beta,\,|z|=1}
      \|\ad(1-zB_{\pm s,I})\|\le \exp(sa_0N),
                   \qquad a_0<\tfrac12 .
\end{equation}

\section{Finite spectra and Green functions}\label{sec:green}

\begin{lem}[Discrepancy of eigenphases]\label{lem:disc}
For an interval $I$ of length $N$, let $\mu_I$ give mass $1/N$ to
each eigenvalue of $U_I$, counted with multiplicity. Uniformly over the
location of $I$ and the drift,
\[
 \sup_{\text{arcs }J}|\mu_I(J)-m(J)|\le C_{\alpha,a} N^{-\kappa},
             \qquad \kappa=\frac1{20(\nu+1)^2}.
\]
\end{lem}
\begin{proof}
Cutting the generator at the two ends of $I$, including all long
jumps across either end, changes it by an operator of trace norm at most
$4\sum_j |j|\,|\widehat a(j)|$ by summing absolute entries. Duhamel's
formula and telescoping the powers of the unitaries yield
\[
 \left|\tr U_I^k-\sum_{j\in I}\langle e_j,U^k e_j\rangle\right|
       \le C_a k \qquad (k\ge1).
\]
By \eqref{eq:cov} the full-line diagonal at site $j$ is
\[
        e(k\alpha j^2+k\beta j)\,F_k(2\alpha j+\beta),
           \qquad F_k(t)=\langle e_0,U_{\alpha,t}^k e_0\rangle .
\]
We have $\|F_k\|_\infty\le1$ and $\|F_k'\|_\infty\le C_a k^2$.
In fact differentiating a modulation inserts $2\pi i X$, and
$\|XU^h e_0\|\le h\|V\|$. The product rule applies on the domain of
$X$ by the bounded commutator. Cauchy--Schwarz on the Fourier
coefficients with weights $1+j^2$ gives
$\sum_j|\widehat F_k(j)|\le C_a(1+k^2)$.

Each Fourier character leaves a quadratic exponential sum. For $H=\lfloor
N^{1/(\nu+1)}\rfloor$, summing $H$ translates of the zero-extended summand and applying
Cauchy--Schwarz bounds the square of its modulus by
\[
            C\left(\frac{N^2}H+
              \frac NH\sum_{h=1}^H
                  \min(N,\|2hk\alpha\|_{\R/\Z}^{-1})\right).
\]
The off-diagonal sums here are geometric. The Diophantine bound gives
\[
       N^{-1}|\tr U_I^k|
          \le C_{\alpha,a}
              \left(k/N+k^{2+\nu/2}N^{-1/(2(\nu+1))}\right).
\]
An elementary version of the Erd\H{o}s--Tur\'an bound \cite{et} suffices. For $M=\lfloor
N^{2\kappa}\rfloor$ the Fej\'er kernel $M^{-1}|\sum_{j=0}^{M-1}e(jt)|^2$ has mass
$O(M^{-1/2})$ outside $\|t\|_{\R/\Z}<M^{-1/2}$ by geometric summation. Enlarge an arc by
this width on each side. Its indicator convolved with the kernel is at least
$1-O(M^{-1/2})$ on the original arc. Integrate against the empirical measure and use the
same argument on the complementary arc. The discrepancy is bounded by
\[
 C\left(M^{-1/2}+\sum_{k=1}^M \frac{|\tr U_I^k|}{Nk}\right).
\]
The preceding bound and $2\kappa(2+\nu/2)+\kappa<1/(2(\nu+1))$ give the claim.
\end{proof}

\begin{prop}[Resolvent estimate]\label{prop:green}
Set $\delta=\kappa/3$ and fix $a_1\in(a_0,1/2)$. For all sufficiently
large $N$, all intervals $I$ of length $N$ and all drifts, if
$|\lambda|=1$ and $\dist(\lambda,\sigma(U_I))\ge e^{-N^\delta}$, then
\begin{equation}\label{eq:green}
       |[(U_I-\lambda)^{-1}]_{ij}|
                        \le \exp(sa_1N-s|i-j|)\qquad(i,j\in I).
\end{equation}
\end{prop}
\begin{proof}
Truncate the logarithm of the chord distance to $\lambda$ from below
at $-N^\delta$. The resulting function has total variation $O(N^\delta)$
and nonnegative angular mean, since the original logarithm has mean zero.
Truncation leaves every eigenvalue term unchanged. Integration by parts
and Lemma~\ref{lem:disc} give
\[
             \log|\det(1-\bar\lambda U_I)|
                       \ge -C N^{1-\kappa+\delta}.
\]
Similarity preserves this determinant for either tilt.
Since $U_I-\lambda=-\lambda(1-\bar\lambda U_I)$, the inverse formula
and \eqref{eq:strict} bound the norm of the tilted inverse by
$\exp(sa_0N+CN^{1-\kappa+\delta})$. For large $N$ the exponent is
at most $sa_1N$. Undo the tilt with the sign of $i-j$ to obtain
\eqref{eq:green}.
\end{proof}

\section{Separation of finite spectra and localization}\label{sec:window}

\subsection{Elimination of simultaneous resonances}

Take two disjoint intervals of radius $L$. On each interval $I$, as
one parameter varies in $[0,1]$, write the finite eigenvalues as
$e(\phi_j)$ with continuous, piecewise analytic real lifts $\phi_j$.
At a normalized analytic eigenvector $v_j$ the derivative of the phase
in turns is given by
\[
 \frac{d\phi_j}{d\beta}=\langle v_j,Xv_j\rangle
   \quad(\alpha\text{ fixed}),\qquad
 \frac{d\phi_j}{d\alpha}=\langle v_j,X^2v_j\rangle
   \quad(\beta\text{ fixed}).
\]
Indeed the respective derivatives of $U_I$ are $2\pi i XU_I$ and
$2\pi i X^2U_I$. Differentiate the eigenvalue equation and take the
inner product with $v_j$. Analytic branches can be chosen locally
even at a collision. Take a Hermitian
Cayley chart avoiding the finite spectrum and apply Rellich's theorem
\cite[Theorem~3.1]{rellich}. One may also split a cluster by its analytic spectral
projection, choose an analytic orthonormal frame, subtract the scalar Taylor terms and
divide by the first power with a nonscalar coefficient. Its distinct eigenspaces split the
dimension, which gives the local assertion by induction. A cluster with all scalar
coefficients needs no splitting. On a finite partition of a compact parameter interval
patch the branches by permutations and integer shifts. The derivative bounds hold on every
piece.

For two windows with separated index ranges, an ordered branch difference in the drift
variable has slope at least one. For variation in the frequency, require the
ranges of $|j|$ in the two windows to be disjoint. Then the squared indices
are ordered and separated by at least one. If all sites have modulus at
most $R_L=\lfloor\exp(L^{\delta/2})\rfloor$, the
slopes have modulus at most $2R_L^2$. Thus the set where two given branches come within
chord distance $2\exp(-L^\delta)$ is covered by at most $C(1+R_L^2)$ intervals of length
$C\exp(-L^\delta)$, by monotonicity of the lift. The number of windows and branch pairs is
polynomial in $R_L,L$. In particular, for every $q>0$ the total $q$-cost for the limsup
is bounded in the tail by
\[
 \sum_{L\ge L_0} C_q(1+L+R_L)^b e^{-q L^\delta}
             \ \longrightarrow\ 0\qquad(L_0\to\infty)
\]
for some fixed $b$, because $\log R_L\le L^{\delta/2}$. Outside a dimension-zero set, all
sufficiently large scales avoid every such simultaneous resonance.

When $\beta$ is fixed, take the countable union of these exceptional
sets over integers $\nu\ge2$ and add the frequencies that fail every
finite-power Diophantine condition. This last set also has Hausdorff
dimension zero. For each $\nu$, its irrational elements lie infinitely
often in the union of $O(k)$ intervals of length $2k^{-1-\nu}$ at
denominator $k$. For any given $q>0$ choose $\nu$ with
$q(1+\nu)>2$ and sum the $q$-cost over $k$. Add the rationals
separately. With a fixed Diophantine frequency, only the drift exceptional
set for its chosen exponent is needed.

\subsection{A bound independent of the containing interval}
Let $d=\rho(x,y)$ when $\beta$ is fixed and $d=|x-y|$ when $\alpha$
is fixed and the drift varies. Choose $L=\lfloor d/4\rfloor$.
Under the threshold assumption in \eqref{eq:loc} with this distance,
$p=3/\delta$ and $C$ sufficiently large, the two intervals of radius
$L$ centered at $x,y$ lie in $[-R_L,R_L]$ and are beyond the last
exceptional scale. Their relevant index ranges are separated by at
least $d-2L\ge2L$.

In a larger integer interval $J$ containing both windows, choose an
orthonormal eigenbasis of $U_J$. For each eigenvalue $\lambda$ at least
one of the two intervals $I$ satisfies
$\dist(\lambda,\sigma(U_I))\ge\exp(-(2L+1)^\delta)$.
Otherwise the two spectra would be within $2\exp(-L^\delta)$ of each
other. We call such an interval good for $\lambda$.

For each eigenvector $v$ at $\lambda$ and the center $j$ of a good
interval we claim that
\begin{equation}\label{eq:weights}
                |v_j|\le\sum_{b\in J}w_b |v_b|,\qquad
                w_b\ge0,\qquad\sum_b w_b\le C e^{-c L}.
\end{equation}
The same weights work for all eigenvectors using that window. To see this, let $A_{\rm
cut}$ remove the links between $I$ and $J\setminus I$ in $A_J$, and $U_{\rm cut}=D_J e^{-i
A_{\rm cut}}$. The restriction of $(U_{\rm cut}-\lambda)v=(U_{\rm cut}-U_J)v$ to $I$ has
inverse controlled by \eqref{eq:green}. Put $\partial I$ equal to the two inside endpoints.
The exponential summability used in Section~\ref{sec:row} and Duhamel give, uniformly in
$J$,
\[
 |(U_{\rm cut}-U_J)_{i b}|\le C
  \exp\big(-h[\dist(i,\partial I)+\dist(b,\partial I)]\big),\qquad i\in I ,
\]
with $h>s$. In detail, each term uses a removed entry connecting $u$ in $I$ to $v'$ outside
$I$, with $|u-v'|\ge\dist(u,\partial I)+\dist(v',\partial I)$. The other two factors are
exponentially decaying propagators for times of modulus at most one. Half their common
decay exponent, also available for the removed entry, supplies the displayed distances and
the remainder sums over both intermediate sites. The same estimate holds for the reverse
orientation. In particular, writing $d_i=\dist(i,\partial I)$ for any
site, we may take
\[
 w_b=C e^{sa_1(2L+1)-h d_b}
                 \sum_{i\in I}e^{-s|j-i|-h d_i}.
\]
Since $|j-i|+d_i=L$ for $i\in I$, the last sum is bounded by
$e^{-sL}\sum_{i\in I}e^{-(h-s)d_i}$. Both this geometric sum after
factoring out $e^{-sL}$ and $\sum_{b\in J}e^{-h d_b}$ are uniformly
bounded. Hence
\[
          \sum_b w_b\le C\exp(sa_1(2L+1)-sL),
\]
exponentially small because $a_1<1/2$.

Split the eigenbasis according to the choice of good window. In each
part multiply \eqref{eq:weights} by the modulus of the coordinate at the
other center and sum. For every $b$ and either center $k$, Cauchy--Schwarz
and orthonormality give
$\sum_v |v_b|\,|v_k|\le1$ over any subset of the basis. Thus
\[
             \sum_v |v_x|\,|v_y|\le 2C e^{-cL}
\]
uniformly in $J$. This bounds each finite-volume matrix element tested
against a Borel function of modulus at most one.

\subsection{Passage to the full line}

Let $J$ increase to $\Z$ and extend $U_J$ by decoupled kicks on the
complement. The cut generators converge strongly to $A$ and are
uniformly bounded. Polynomial approximation of the exponential gives
strong convergence of the unitaries and their adjoints, hence of
continuous functions of them. The supremum over continuous tests of
modulus at most one is the total variation of the matrix spectral
measure. This proves \eqref{eq:loc} with the relevant distance.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:main}]
For fixed $y$ the threshold in \eqref{eq:loc} is met for all sufficiently
large $|x|$. Taking $f(z)=z^n$ and using $\rho(x,y)\ge|x-y|-2|y|$
gives \eqref{eq:moment} for every $0<\gamma<2c$, since the remaining
sum is a geometric tail plus finitely many bounded terms. Each orbit
$\{U^n e_y:n\in\Z\}$ is precompact by uniform approximation by its
projections onto finite intervals.

A nonzero projection of this orbit onto the continuous spectral
subspace would still be precompact. By Wiener's criterion the Ces\`aro
mean of its squared norm in every finite interval tends to zero,
contradicting uniform approximation of that orbit by a sufficiently
large finite interval. All basis vectors therefore belong to the pure
point subspace.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:drift}]
For \eqref{eq:average} only the two chosen windows are needed. Translate
the first center to zero by \eqref{eq:cov}. This shifts the uniform drift
by a constant and adds only a scalar phase, which preserves $\corr$.
There are $O(L^2)$ pairs of branches and the derivative difference is
$O(L)$. Thus the exceptional drift set at this scale has length at most
$C L^3 e^{-L^\delta}$. Use $\corr\le1$ there, and the exponential
bound from the two good-window alternatives on the complement.
The integral is well defined since one can take the supremum over
a countable dense collection of continuous tests. Increasing the
constant for bounded separations proves \eqref{eq:average}.
\end{proof}

\section{Analytic parameter dependence}\label{sec:paths}

\begin{cor}\label{cor:path}
Let $\beta=\beta(\alpha)$ be real analytic on an open real interval,
and let $a=a(\theta,\alpha)$ be real analytic jointly in the angle and
the parameter, with period $2\pi$ in the angle. The conclusions of
Theorem~\ref{th:main} and \eqref{eq:loc} hold outside a set of
$\alpha$ of Hausdorff dimension zero on this interval.
\end{cor}
\begin{proof}
Work on a compact subinterval, then use a countable exhaustion.
At each fixed frequency the proof of \eqref{eq:zero} freezes the
symbol and varies an auxiliary drift. The resulting bound on cofactors
is uniform in that drift for the frozen symbol and frequency. No
uniform choice of the test time $m$ across frequencies is necessary.

For the simultaneous-resonance step consider only pairs of centers with absolute-value
separation at least $4L$, as used in the proof. Let $u$ be the largest radius of the inner
window and $v$ the smallest radius of the outer window. Then $v-u\ge2L$. The derivative in
turns on the outer branch minus the inner one is at least
\[
       (v-u)(v+u)-\|\beta'\|_\infty(v+u)
                    -\|\partial_\alpha a(\cdot,\alpha)\|_\infty/\pi ,
\]
for large $L$, where the last norm is uniform on the compact subinterval. Indeed the direct
diagonal derivative uses $j^2+\beta' j$, bounded below on the outer window by
$v^2-\|\beta'\|_\infty v$ as soon as $2v>\|\beta'\|_\infty$. Each kick derivative in
operator norm is at most the sup norm of the generator derivative by Duhamel. Thus ordered
slopes are at least one for all sufficiently large $L$ and their upper bound is
$O(1+R_L^2)$. The same covering argument applies.
\end{proof}

\begin{cor}[Physical normalization]\label{cor:physical}
Fix $k,\xi\in\R$. For the Floquet operator
\[
          \exp[-i\hbar(X+\xi)^2/2]\,
          \exp[-i(k/\hbar)\cos\theta],\qquad \hbar>0 ,
\]
exponential dynamical localization in the sense of \eqref{eq:moment}
holds outside a set of $\hbar$ of Hausdorff dimension zero.
\end{cor}
\begin{proof}
Put $\alpha=-\hbar/(4\pi)$, $\beta=2\xi\alpha$ and
$a(\theta,\alpha)=-k\cos\theta/(4\pi\alpha)$. The remaining diagonal
factor $\exp(-i\hbar\xi^2/2)$ is a scalar. Apply
Corollary~\ref{cor:path} on $\alpha<0$ and use invariance of Hausdorff
dimension under nonzero linear changes of variable.
\end{proof}


\begin{thebibliography}{9}

\bibitem{review}
G.~Benenti, G.~Casati, J.~Gong and Z.~Zou,
\emph{The quantum kicked rotor: a paradigm of quantum chaos.
Foundational aspects and new perspectives}, preprint, 2026.
\href{https://arxiv.org/abs/2604.12316}{arXiv:2604.12316}.

\bibitem{bourgain}
J.~Bourgain,
\href{https://doi.org/10.2307/3597190}{\emph{Estimates on Green's
functions, localization and the quantum kicked rotor model}},
Ann. of Math. (2) \textbf{156} (2002), 249--294.

\bibitem{fgp}
S.~Fishman, D.~R.~Grempel and R.~E.~Prange,
\href{https://doi.org/10.1103/PhysRevLett.49.509}{\emph{Chaos, quantum
recurrences, and Anderson localization}},
Phys. Rev. Lett. \textbf{49} (1982), 509--512.

\bibitem{guarneri}
I.~Guarneri,
\href{https://doi.org/10.1007/s00023-009-0008-9}{\emph{On the spectrum
of the resonant quantum kicked rotor}},
Ann. Henri Poincar\'e \textbf{10} (2009), 1097--1110.

\bibitem{et}
L.~Kuipers and H.~Niederreiter,
\emph{Uniform Distribution of Sequences},
Pure and Applied Mathematics, Wiley, New York, 1974, Chap.~2.

\bibitem{rellich}
E.~Mengi, E.~A.~Y{\i}ld{\i}r{\i}m and M.~K{\i}l{\i}\c{c},
\href{https://doi.org/10.1137/130933472}{\emph{Numerical optimization
of eigenvalues of Hermitian matrix functions}},
SIAM J. Matrix Anal. Appl. \textbf{35} (2014), 699--724.
\href{https://arxiv.org/abs/1109.2080}{arXiv:1109.2080}.

\bibitem{shi}
Y.~Shi and L.~Wen,
\emph{All coupling Anderson localization in the quantum kicked rotor model},
preprint, 2026.
\href{https://arxiv.org/abs/2611.18320}{arXiv:2611.18320}.

\end{thebibliography}
\end{document}